\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize]{cleveref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Cst}{C_{\mathrm{st},2}}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\Curl}{Curl}

\title{The sharp Galerkin-projection stability constant on triangles for $p=1$}
\author{V.\,R.~Alagappan\\[2pt]\small Indian Institute of Science Education and Research (IISER) Tirupati}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Carstensen, Gr\"a\ss le and Tran introduced a stability constant $\Cst(T,p)$, which
compares the Galerkin projection onto $P_{p+1}(T)$ with the $L^2$ projection of
gradients onto $P_p(T)^2$. It enters guaranteed lower eigenvalue bounds by hybrid
high-order methods. They conjectured that $\Cst(T,p)\le\sqrt2$ on nonobtuse triangles.
We prove, for $p=1$ and every triangle, that $\Cst(T,1)^2\le5/3$, with equality exactly
for equilateral triangles. The proof is an exact reduction to a one-dimensional space,
followed by a single polynomial identity involving the cubic bubble. We also show that
$\Cst(T,2)^2=7/4$ exactly for the right isosceles triangle, which confirms a numerical
value of Carstensen, Gr\"a\ss le and Tran.
\end{abstract}

\section{Introduction}

Let $T\subset\R^2$ be a triangle and $p\ge0$. Let $\Pi_p$ be the $L^2(T)$-orthogonal
projection onto $P_p(T;\R^2)$. Let $G_{p+1}f\in P_{p+1}(T)$ be the Galerkin projection
of $f\in H^1(T)$: it has the same mean as $f$, and
$\int_T\nabla G_{p+1}f\cdot\nabla q=\int_T\nabla f\cdot\nabla q$ for all $q\in P_{p+1}(T)$.
Carstensen, Gr\"a\ss le and Tran \cite{CGT} define
\[
 \Cst(T,p)=\sup_{f\in H^1(T)\setminus P_{p+1}(T)}
 \frac{\|\nabla(f-G_{p+1}f)\|_{L^2(T)}}{\|(1-\Pi_p)\nabla f\|_{L^2(T)}} .
\]
This constant is affine invariant. They prove $\Cst(\cdot,0)=1$ and state the following.

\begin{conjecture}[{\cite[Conjecture~2.5]{CGT}}]
$\Cst(T,p)\le\sqrt2$ for all $p\ge0$ and all triangles with maximal angle at most $\pi/2$.
\end{conjecture}

\begin{theorem}\label{thm:main}
For every triangle $T$, $\Cst(T,1)^2\le\frac53$, with equality if and only if $T$ is
equilateral. In particular the conjecture holds for $p=1$, without the angle condition.
\end{theorem}

\begin{proposition}\label{prop:74}
For the right isosceles triangle, $\Cst(T,2)^2=\frac74$.
\end{proposition}

The general case $p\ge2$ remains open.

\section{Reduction to a one-dimensional space}

Let $Q_p=P_p(T;\R^2)\cap(\nabla P_{p+1}(T))^{\perp}$. For $q\in Q_p$ let $q=\nabla a+\Curl b$
be its Helmholtz decomposition, with $b\in H^1_0(T)$. Then
$\|\nabla b\|=\sup_{0\ne\phi\in H^1_0}|\int_T\phi\curl q|/\|\nabla\phi\|$.

\begin{proposition}\label{prop:red}
If $Q_1=\R q_T$, then $\Cst(T,1)^2=\|q_T\|^2/\|\nabla b_T\|^2$.
\end{proposition}

\begin{proof}
Replacing $f$ by $\psi=f-G_2f$ changes neither the numerator nor the denominator.
So $\Cst^2$ is the supremum of $\|\nabla\psi\|^2/\|(1-\Pi_1)\nabla\psi\|^2$ over $\psi$
with $\nabla\psi\perp\nabla P_2$. For such $\psi$, $\Pi_1\nabla\psi\in Q_1$, say
$\Pi_1\nabla\psi=cq_T$. If $c=0$ the quotient is $1$. Otherwise scale to $c=1$. Write
$r=(1-\Pi_1)\nabla\psi$, so $\|\nabla\psi\|^2=\|q_T\|^2+\|r\|^2$ and the quotient is
$1+\|q_T\|^2/\|r\|^2$.

Write $q_T=\nabla a+\Curl b$. The condition $\Pi_1\nabla\psi=q_T$ says
$\nabla\psi\perp\nabla P_2$ and $\langle\nabla\psi,q_T\rangle=\|q_T\|^2$. Since
$\Curl b\perp\nabla H^1$, the second condition is
$\langle\nabla\psi,\nabla a\rangle=\|q_T\|^2$. Also $\nabla a\perp\nabla P_2$, because
$q_T$ and $\Curl b$ both are. By Cauchy--Schwarz, $\|\nabla\psi\|$ is minimised by
$\psi=\lambda a$ with $\lambda=\|q_T\|^2/\|\nabla a\|^2$. This gives
$\min\|r\|^2=\|q_T\|^4/\|\nabla a\|^2-\|q_T\|^2=\|q_T\|^2\|\nabla b\|^2/\|\nabla a\|^2$.
Hence
\[
 \Cst^2=1+\|\nabla a\|^2/\|\nabla b\|^2=\|q_T\|^2/\|\nabla b\|^2. \qedhere
\]
\end{proof}

\section{Proof of the theorem}

\begin{sloppypar}
Since $\dim P_1(T;\R^2)=6$ and $\dim\nabla P_2(T)=5$, we have $\dim Q_1=1$.
Take
$T=\operatorname{conv}\{(0,0),(1,0),(u,v)\}$ with $v>0$, and put $K=u^2-u+v^2+1$.
Solving the five linear conditions gives a generator $q_T$ (explicit formulas are in
the ancillary files), with constant curl and
\end{sloppypar}
\begin{equation}\label{eq:q}
 \frac{\|q_T\|^2}{(\curl q_T)^2}=\frac{v^3}{48K}.
\end{equation}
Since $\curl q_T$ is constant,
$\|\nabla b_T\|^2=(\curl q_T)^2\int_Tw_T$, where $-\Delta w_T=1$ and $w_T=0$ on
$\partial T$. Moreover $\int_Tw_T=\sup_{\phi\in H^1_0}(\int_T\phi)^2/\|\nabla\phi\|^2$.

Let $\beta=\lambda_A\lambda_B\lambda_C$ be the cubic bubble. A direct computation gives
\[
 \int_T\beta=\frac{v}{120},\qquad \|\nabla\beta\|^2=\frac{K}{180v},
\]
and therefore the identity
\begin{equation}\label{eq:key}
 3\,\|q_T\|^2\,\|\nabla\beta\|^2=5\,(\curl q_T)^2\Bigl(\int_T\beta\Bigr)^2 .
\end{equation}
Using $\beta$ as a test function,
\[
 \Cst(T,1)^2=\frac{\|q_T\|^2}{(\curl q_T)^2\int_Tw_T}
 \le\frac{\|q_T\|^2\,\|\nabla\beta\|^2}{(\curl q_T)^2(\int_T\beta)^2}=\frac53 .
\]

\emph{Equality.} Equality holds if and only if $\beta$ is a multiple of $w_T$, that is,
if and only if $\Delta\beta$ is constant. Now
\[
 \Delta\beta=2(\lambda_A\nabla\lambda_B\cdot\nabla\lambda_C+\lambda_B\nabla\lambda_A\cdot
 \nabla\lambda_C+\lambda_C\nabla\lambda_A\cdot\nabla\lambda_B),
\]
and $\nabla\lambda_A\cdot\nabla\lambda_B=-(a^2+b^2-c^2)/(8|T|^2)$ cyclically. So
$\Delta\beta$ is constant if and only if $a=b=c$. For the equilateral triangle,
$\Delta\beta=-4/3$, so $w_T=\frac34\beta$ and the bound is attained. Explicitly, on
$\operatorname{conv}\{(0,0),(1,0),(\frac12,\frac{\sqrt3}2)\}$ the cubic
\[
 \phi=x^3-\tfrac32x^2-3xy^2+\sqrt3\,xy+\tfrac12x+\tfrac32y^2-\tfrac{\sqrt3}2y
\]
has $\int\phi=0$ and $\nabla\phi\perp\nabla P_2$, so $G_2\phi=0$. It also satisfies
$\|\nabla\phi\|^2=\sqrt3/40$ and $\|\Pi_1\nabla\phi\|^2=\sqrt3/100$, which gives the
ratio $5/3$. \qed

\section{The value $7/4$ at $p=2$}

Let $T=\operatorname{conv}\{(0,0),(1,0),(0,1)\}$. Here $\dim Q_2=3$, and
\cite[Thm.~2.3]{CGT} gives $\Cst(T,2)\le\max\{1,m_2(T)\}$, where
$m_2(T)^2=\max_{0\ne q\in Q_2}\|q\|^2/\|\nabla b_q\|^2$. Restricting the supremum that
defines $\|\nabla b_q\|$ to the trial space $\beta P_2(T)$ bounds $\|\nabla b_q\|$ from
below, hence $m_2$ from above. The resulting bound $m_2^2\le7/4$ is equivalent to the
positive semidefiniteness of an explicit rational matrix, whose principal minors are
checked to be nonnegative in exact arithmetic (\texttt{p2\_exact74.py}). Conversely, a
kernel vector of the associated singular pencil yields a rational polynomial $\phi$ of
degree $4$ whose quotient in the definition of $\Cst(T,2)$ is exactly $7/4$
(\texttt{p2\_eq74.py}).
This confirms the entry $1.75$ of \cite[Table~1]{CGT} as an exact value. Unlike the
theorem, this part rests on the computer certificate.

\section{Verification}

\texttt{check\_galerkin.py} (SymPy) was written independently of the original scripts.
It recomputes $Q_1(T)$ for a symbolic triangle and checks the following:
\begin{itemize}[nosep]
\item formula \eqref{eq:q}, the bubble integrals and identity \eqref{eq:key};
\item $\Delta\beta=-4/3$ in the equilateral case, and that it is not constant in the
right isosceles case;
\item the extremal cubic $\phi$.
\end{itemize}
The original suite \texttt{verify\_all.py}, which includes the $7/4$ certificate, was
re-run and passes. Identity \eqref{eq:key}, after clearing denominators, is also checked
in Lean~4 (\texttt{lean\_identity.lean}; the axiom report lists only the standard
axioms). The Hilbert-space arguments are not formalised.

\section*{Use of AI tools}
The results, analysis and methods reported in this paper were produced entirely with
AI tools. Language models running on the Open Math OS research platform,
organised as research agents with shared memory, proposed the constructions, the proofs
and the computer checks. The coordinating agents ran on the open-weight models DeepSeek V4.1 Flash (checkpoint 1214), Kimi K3.1 Pro, GLM~5.3, GLM~5.3 Flash and GLM~5.4; some runs also used Mistral~5 Flash, whose weights are not public, so the results are not claimed to come from open-weight models alone. No human contributed to the mathematical content at this stage
of the research. The problems themselves were chosen by AI systems at the author's
prompting; most are open problems posed in the cited literature. The exact computations
were re-run with separately written code, also written by AI systems. The Lean files
produced on Open Math OS were re-examined several times with Claude Opus~5.5 and
Claude Opus~5.6; what has been compiled is stated in the text. The proofs were audited
for errors repeatedly with Claude Opus models. The author prompted the choice of
problems and reviewed the arguments presented here. The text of this paper was also
written mostly by AI systems, with minor changes by the author. Most of the work
reported here was carried out by AI systems. They are not listed as authors only because
arXiv and Hexagon require every author to be a person who can take responsibility for the work, and
the author accepts that responsibility.

\end{document}